\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.96in,centering,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={When One Product Halves Subrank: Exact Collapse Laws for Perturbed Diagonal Tensors and Four-Site Networks},
pdfauthor={Kevin Cui},pdflang={en-US}}
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-> cmsy10}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\D}{\Delta}
\newcommand{\Q}{\mathrm Q}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\sr}{\mathrm{sr}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\cod}[1]{{\small\ttfamily #1}}
\newcommand{\tpose}{^{\top}}

\title[When one product halves subrank]{When One Product Halves Subrank:\\ Exact Collapse Laws for Perturbed Diagonal Tensors\\ and Four-Site Networks}
\author{Kevin Cui}
\thanks{OpenAI's ChatGPT (Codex) assisted substantially with research,
writing, and formal proofs. The author assumes responsibility for the
contents of this manuscript.}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
Adding $d$ slice-rank terms to the diagonal tensor $\Delta_r$ can
destroy at most $d$ of its $r$ labels, so in order three the exact
subrank never drops below $r-d$. How fragile is $\Delta_r$ in order
four and higher once arbitrary partition-rank cuts are allowed? We
prove that in order four, even a single product ($d=1$) cuts the exact
subrank in half to $r/2+O(\sqrt r)$ uniformly over every field, and
for all $0\le d<r$ the minimum surviving subrank has exact order
$\max\{r/(d+1),(r-d)^{1/3}\}$, achieved on a single prescribed cut
$12\mid 34$. In particular, a perturbation of vanishing relative
partition rank $d=\lfloor r^{2/3}\rfloor$ already collapses $\Delta_r$
to the $\Theta(r^{1/3})$ order of a generic four-tensor. We extend this
sharp dichotomy to balanced cuts in every even order $2m$, to uniform
perturbations chosen before an arbitrary rank-$u$ input, and to direct
sums with a cut-constrained summand. Combining a leading-row
filtration with dual-tensor incidence bounds, we further prove a sharp
fiber-size and transcendence-degree bound for $K_4$ four-site tensor
networks over every field, yielding fixed $n$th tensor powers
($n\ge 3073$) where deleting words of total cut rank at most
$8^{-\lfloor n/7\rfloor}r$ collapses both the retained and deleted
images to $\Theta(r^{1/3})$, even while reoptimizing on the retained
words recovers all $r$ labels and $r$ is at least a third of the
optimum on a set of powers of lower density at least $1/15$. A bundled
standalone Lean 4 formalization (Lean/Mathlib 4.37.1, sorry-free)
certifies the main infinite-field four-site estimates, accompanied by
an integer threshold verification script.
\end{abstract}
\maketitle

\section{The minimum after a perturbation}

In order three, perturbing the diagonal tensor of length $r$ by $d$
products across arbitrary cuts can eliminate at most $d$ labels,
leaving exact subrank at least $r-d$. In order four, this linear
stability shatters completely: a single product across a two-pair cut
already cuts the surviving subrank in half to $r/2+O(\sqrt r)$ over
every field, and $d=\lfloor r^{2/3}\rfloor$ products---a vanishing
fraction of $r$---collapse the diagonal all the way to
$\Theta(r^{1/3})$, the subrank scale of a generic four-tensor. This
paper determines the exact minimax law across the entire range of
perturbation budgets, extends it to higher even orders and uniform
perturbations, and proves a sharp fiber estimate for four-site tensor
networks that turns this collapse into exponential-scale cancellation
inside fixed tensor powers.

To state the results precisely, write
$\D_r=\sum_{i=1}^r e_i^{\otimes k}$ over a field $\F$, with
the order $k$ specified by context. The \emph{exact subrank} $\Q(T)$
is the largest $s$ for which applying an independent linear map on
each factor of $T$ gives $\D_s$. A product across a cut $A\mid A^c$
is a tensor of the form $U_A\otimes V_{A^c}$, with $A$ nonempty
and proper. The least number of such terms summing to $E$ is its
partition rank $\pr(E)$. The terms can use different cuts.
Restricting to cuts with a singleton side gives slice rank $\sr(E)$.

For a perturbation by $d$ slices one can recover at least $r-d$
labels \cite[Lemma~2.1]{Direct}. In order three this covers every
cut. In order four a single product on $12\mid34$ can already
have high slice rank. Set
\[
 M_{\F}(r,d)=
   \min_{\pr(E)\le d}\Q(\D_r+E),\qquad k=4 .
\]
Define $M_{\F}^{12\mid34}(r,d)$ by allowing only the cut $12\mid34$.
Here the budget is the matrix rank of the corresponding flattening
of $E$. For either definition the minimum is zero if $d\ge r$.

\begin{theorem}\label{th:four}
For every field and $0\le d<r$,
\[
 M_{\F}(r,d)\ \asymp\
 M_{\F}^{12\mid34}(r,d)\ \asymp\
     \max\left\{\frac r{d+1},(r-d)^{1/3}\right\}.
\]
The implicit constants are absolute. Over an infinite field let
\[
 g=\max\left\{\left\lfloor\frac r{d+1}\right\rfloor,
                  \left\lfloor(r-d)^{1/3}\right\rfloor\right\}.
\]
Then
\begin{equation}\label{eq:seven}
    g\le M_{\F}(r,d)\le M_{\F}^{12\mid34}(r,d)\le 7g .
\end{equation}
\end{theorem}

For instance, with $d=\lfloor\sqrt r\rfloor$ the minimum has
order $\sqrt r$. With $d=\lfloor r^{2/3}\rfloor$ it has order
$r^{1/3}$. Thus a perturbation of vanishing relative partition
rank can reduce the subrank to the order of the subrank of a
generic four-tensor over an algebraically closed field
\cite{DMZ}. The estimate concerns the worst perturbation of a
specified tensor. The existence proof below does not prescribe
the entries of that perturbation.

\subsection*{Relation to earlier work}
Derksen, Makam and Zuiddam \cite[Theorem~5.2]{DMZ} used generic
tensors to construct two order-$k$ summands with subranks
$O_k(r^{1/(k-1)})$ whose direct sum yields $r$ labels.
Chen and Ye \cite[Corollary~1.4]{CY} proved the matching
general upper bound in terms of the two subranks. In particular,
the exponent of this gap for unrestricted pairs is known.
Here we ask how much of the gap can still occur when a summand
is constrained by a specified family of cuts, and when its
factors must arise from local maps on a prescribed graph.
For instance, our four-site example has two images of subrank
$\Theta(r^{1/3})$, although one comes from words of total
cut rank $o(r)$ and their sum is exactly $\D_r$. The bound
on that sum of cut ranks refers to a fixed supply of words.
The results below give no separation between the optimum
for the full source and the optimum for the retained source.

\subsection*{Balanced cuts}
Let $k=2m$ with $m\ge2$. A cut is balanced if both sides have
$m$ factors. Define $M_{\F,m}(r,d)$ by allowing a sum of $d$
products on balanced cuts of order $2m$. Write
$M_{\F,m}^{\mathrm{fix}}$ for a single fixed balanced cut.
Put
\[
  \Phi_m(r,d)=\max\left\{
  \left(\frac r{d+1}\right)^{1/(m-1)},\ (r-d)^{1/(2m-1)}\right\}.
\]

\begin{theorem}\label{th:even}
For $1\le d<r$ and every field,
\[
 \Phi_m(r,d)\ \ll_m\ M_{\F,m}(r,d)
    \le M_{\F,m}^{\mathrm{fix}}(r,d)\ \ll_m\ \Phi_m(r,d).
\]
If one also permits $a$ slices, with $a+d<r$, replace $r$ by
$r-a$ in $\Phi_m$. In orders above four the assertion leaves out
products with unequal nonsingleton sides. With zero balanced
products the minimum after $a$ slices is exactly $r-a$.
\end{theorem}

We use three ingredients. First, after selecting one output
mode, we orient each balanced cut away from it. A common matrix
with independent sets of columns absorbs the constraints on
the remaining modes in sequence. Second, Chen and Ye's estimate
for geometric rank gives the second term of $\Phi_m$
\cite[Theorem~1.3]{CY}. We give a direct proof of this step for
a perturbed diagonal over an infinite field. Third, we count the
parameters in a factorization of a prescribed matrix product.
The count works at every possible intermediate rank.

Two changes of quantifier give different extremal problems.
In Section~\ref{sec:uniform} the perturbation is chosen first.
It must work on \emph{every} input of bounded tensor rank.
Section~\ref{sec:activation} fixes a bound on the subrank of one
part of a direct sum. Both problems have matching bounds up to
constants depending only on the order.

The network application involves a more restrictive perturbation.
In a complete graph with four vertices, every edge carries an
index shared by its endpoints. Only four local matrices may
be chosen. Section~\ref{sec:blocks} gives a parameter estimate
for general permutations of the indices. Section~\ref{sec:dual}
uses the graph itself to bound the size of every fiber of the
map from local matrices to the output tensor. This is the step
that gives the sharp exponent in Theorem~\ref{th:density}.
Sections~\ref{sec:words} and~\ref{sec:density} distinguish the
effect of deleting summands from a particular restriction from
the optimum after deleting them at the source.

\section{Recovery by linear constraints}\label{sec:constraints}

We first recall why the slices may be removed at cost one.
If $U$ is a summand separated at a singleton, project that
mode onto the quotient by its distinguished vector. Choose
a coordinate where the vector is nonzero and discard this
coordinate in every other mode. The images of the other basis
vectors in the quotient are independent. Changing basis leaves
a diagonal shorter by one, together with the images of the
remaining errors. A zero term may simply be ignored.
Repeating proves the needed instance of \cite[Lemma~2.1]{Direct}.
Conversely, to suppress $a$ coordinates subtract their diagonal
terms. Thus allowing $a$ additional slices has exactly the effect
of replacing $r$ by $r-a$ in the minimum, for any fixed family
of allowed cuts stable under the coordinate inclusions.

\begin{lemma}\label{lem:recover}
Suppose $E$ is a sum of $d$ products on balanced cuts.
Let $H$ be an $s$-by-$r$ matrix whose columns still span
$\F^s$ after deleting any $d s^{m-1}$ of them. Here and below
this means deletion of \emph{at most} the stated number.
Then $\Q(\D_r+E)\ge s$.
\end{lemma}
\begin{proof}
Number the $2m$ modes in order. From each cut choose the side
not containing the last mode. Write $d_i$ for the number of
chosen sides whose last index is $i$. Construct the first
$2m-1$ matrices in increasing order of $i$.

For a term assigned to $i$, contract the other $m-1$ modes
of its chosen factor against the rows already constructed.
This gives at most $s^{m-1}$ vectors at mode $i$. Let $U_i$
be the span of these vectors for all its assigned terms.
There is a set $J_i$ of $\dim U_i\le d_i s^{m-1}$ positions
on which restriction of $U_i$ is injective. To obtain the
matrix at mode $i$, start with $H$ and modify only the columns
in $J_i$ until every row annihilates $U_i$. Indeed the coordinate
forms on $J_i$ restrict to a basis of $U_i^*$. This kills the
assigned terms, and all earlier vanishing equations persist.

Outside $\bigcup_i J_i$ every constructed matrix agrees with
the same $H$. Choose $s$ common columns giving an invertible
matrix. Project the last mode onto those positions and invert
the common matrix in the other modes. Exactly $\D_s$ remains.
\end{proof}

Over an infinite field use the powers $0,\ldots,s-1$ of $r$
distinct field elements as the rows of $H$. The Vandermonde
determinant gives
\begin{equation}\label{eq:recover}
             s+d s^{m-1}\le r\quad\Longrightarrow\quad
                     \Q(\D_r+E)\ge s .
\end{equation}
This proves the first lower bound of Theorem~\ref{th:even},
with integer rounding, and gives the first term of $g$ in
Theorem~\ref{th:four} after removing any slices. More precisely,
if $a+b=d$ with $a$ slices and $b$ two-pair products, then
$(r-a)/(b+1)\ge r/(d+1)$.

For a finite field of size $q$, suppose $s\ge1$ satisfies
$s+d s^{m-1}\le r/8$. Choose $H$ uniformly. Failure requires
a nonzero linear combination of its rows supported on at most
$r/8$ positions. A fixed nonzero combination is uniform in
$\F^r$, so the probability of failure is at most
\[
   q^{s-r+r/8}\sum_{j\le r/8}\binom rj
     \ \le\ 2^{-3r/4}\left(\frac87\,7^{1/8}\right)^r<1.
\]
The binomial bound follows by weighting the terms by $7^{-j}$.
This gives the first term of $\Phi_m$ up to a constant depending
only on $m$. When it yields no positive integer $s$, that term
is bounded and a nonzero tensor gives one label. Nonvanishing
for $d<r$ also follows from the next argument.

\section{The second lower bound}\label{sec:cubic}

For a $k$-tensor, geometric rank is the codimension over an
algebraic closure of the zero locus of the multilinear map
obtained by contracting in the first $k-1$ modes. For a diagonal
this codimension is $r$. For each of $d$ error products choose
the factor avoiding the last mode. Its evaluation is one scalar
equation. Intersecting the zero locus for $\D_r+E$ with these
$d$ hypersurfaces gives a subset of the diagonal's zero locus.
All equations are homogeneous, so a component of largest
dimension meets their common zero set at the origin. Successive
hypersurface sections reduce its dimension by at most $d$.
Consequently
\[
        r-d\le\gr(\D_r+E)\ll_k\Q(\D_r+E)^{k-1},
\]
where the second inequality is \cite[Theorem~1.3]{CY}.
For infinite fields \cite[Proposition~6.1]{CY} gives the
strict upper bound $(\Q+1)^{k-1}$ for geometric rank.
This proves the remaining lower bounds.

\subsection*{A proof for the diagonal over an infinite field}
For clarity we give a direct argument that also explains
the integer threshold used in the formal proof. It works for
all error cuts, in every order $k\ge3$.

\begin{proposition}\label{prop:power}
Let $\F$ be infinite and $T=\D_r+E$, with $\pr(E)\le d$.
For $s\ge1$ satisfying $s^{k-1}+d\le r$, choose $s$ generic
rows in each of the first $k-1$ modes. The $s^{k-1}$ resulting
vectors in the last mode are linearly independent. In particular
$\Q(T)\ge s$.
\end{proposition}
\begin{proof}
Write $a=k-1$ and work first over the field generated by the
$N=asr$ independent row entries. Denote the resulting vectors by
$V_j$ for $j\in[s]^a$. Suppose there is a dependence.
Pick a tuple $p$ with nonzero coefficient and normalize to
\[
                     V_p=\sum_{j\ne p} c_j V_j .
\]
Let $x$ be the first of the $a$ input rows for $p$, and write
the other rows of $p$ as $x+b_2,\ldots,x+b_a$.
Record the entries of all rows outside $p$ and of all $b_i$,
a total of $N-r$ scalars. Also record the $s^a-1$ coefficients
$c_j$. For each error product evaluated on $p$, record the
single scalar obtained from its factor avoiding the last mode.
Let $L$ be the field generated by all recorded elements over $\F$.

Every coordinate of $V_j$ with $j\ne p$ is a polynomial in
$x$ of degree at most $a-1$ over $L$, since at least one
of its rows was recorded intact. In $V_p$ the error contributions
have the same degree bound because one nonempty factor is
already recorded. The diagonal contribution in position $i$
is $x_i\prod_{\ell=2}^a(x_i+b_{\ell i})$. Hence each $x_i^a$
is a polynomial in $x$ of degree at most $a-1$ over $L$.
Repeated substitution lowers total degree. The algebra $L[x]$
is spanned by monomials in which every exponent is less than
$a$. It is finite dimensional over $L$.

All original row entries are therefore algebraic over $L$.
Their transcendence degree is $N$, but the number recorded
is at most $N-r+s^a-1+d<N$. This is impossible. A nonzero
maximal minor stays nonzero at some specialization over the
infinite base field. Map the resulting independent vectors to
zero except for the constant tuples, whose images are the
corresponding distinct coordinate vectors.
\end{proof}

This proof uses only the diagonal leading monomials. It gives
a special case of the completeness estimate of Chen and Ye,
with a degree argument tailored to partition rank errors.

\section{Upper bounds on one cut}\label{sec:upper}

We use the following parameter count. It is convenient to include
the finite-field version, since a dimension count alone gives no
point over a specified finite field.

\begin{lemma}\label{lem:matrix}
Suppose $X,Y$ have $d$ columns and $L$ rows and $XY\tpose$ is
prescribed. Over a finite field of size $q$ there are at most
$q^{dL+d^2}$ possible pairs. Over an extension of a field $K$
containing the prescribed matrix, the entries of the pair have
transcendence degree at most $dL+d^2$ over $K$.
\end{lemma}
\begin{proof}
Let $h=\rk Y$. Record a $d$-by-$d$ matrix with kernel
$\operatorname{im}Y\tpose$. For a given record there are at most
$hL$ parameters for $Y$. Once $Y$ is given, each row of $X$
satisfies a linear system of rank $h$, requiring at most $d-h$
further parameters. The rank $h$ is determined by the recorded
matrix. This proves both assertions.
\end{proof}

\begin{proposition}\label{prop:count}
Let $k=2m$. For any fixed tensor $T$ of side $r$ and positive
integers $s,d$ satisfying
\begin{equation}\label{eq:count}
                    d s^m>2m r s+d^2 ,
\end{equation}
there exists $E$ on a single prescribed balanced cut, of
flattening rank at most $d$, such that $\Q(T+E)<s$.
\end{proposition}
\begin{proof}
Use independent matrices $X,Y$ with $r^m$ rows and $d$ columns
and let the flattening of $E$ be $XY\tpose$. A restriction to
$\D_s$ requires $2m$ matrices of size $s$ by $r$, each of full
row rank. Their tensor products on the two sides have full row
rank $s^m$. Denote these products by $A,B$. The proposed
restriction prescribes $(AX)(BY)\tpose$.

For a finite field choose $X,Y$ independently and uniformly.
For fixed maps, $AX,BY$ are independent uniform matrices.
Lemma~\ref{lem:matrix} and a union bound make the success
probability at most $q^{2mrs+d^2-ds^m}<1$.

For an infinite field take all $2dr^m$ entries of $X,Y$ to be
independent indeterminates. Even allowing the maps in an
extension field, the parameters available are at most
\[
         2mrs + 2d(r^m-s^m)+d s^m+d^2 .
\]
Indeed the middle term is the total nullity in passing to
$AX,BY$, and the last two terms come from Lemma~\ref{lem:matrix}.
This contradicts \eqref{eq:count}.

For the specialization step one may argue as follows. If every
pair over the base field admitted maps, choose such maps as
functions of the entries. Take an ultrafilter on the space of
pairs containing every set on which a nonzero polynomial in
the entries does not vanish. This family has the finite
intersection property over an infinite field. In the resulting
ultrapower the coordinate functions are algebraically independent
and the chosen maps still satisfy the restriction equations,
a contradiction. The same argument allows the maps in an
algebraic closure at each point.
\end{proof}

In particular, in order four one may first spend $d-b$ terms
deleting diagonal coordinates. The deleted terms also factor
on the prescribed balanced cut. Put $n=r-d+b$. For every
$1\le b\le d$ we have
\begin{equation}\label{eq:integer}
 M_{\F}^{12\mid34}(r,d)\le
 \min\left\{r-d,\left\lfloor
       \frac{2n+\sqrt{4n^2+b^3}}{b}\right\rfloor\right\}.
\end{equation}
Zero padding an error from the smaller space does not change
the subrank of the padded perturbed tensor. The strict inequality
in \eqref{eq:count} accounts for the floor, including the case
of an integer root.

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:four}]
The estimate $7g$ works over all fields. If $g=1$, then $r-d<8$
and deleting $d$ labels suffices. If $r\le7g$, take zero error.
Otherwise $g\ge2$, $r\ge7g+1$, and
$r<(g+1)(d+1)$ implies $d\ge5$. Choose
\[
 b=\min\{d,2(g+1)^2\},\qquad n=r-d+b,\qquad s=7g+1.
\]
We have $5n\le(6g+5)b$. For $b=d$ this follows from
$r\le d(g+1)+g$ and $d\ge5$. Otherwise use
$r-d<(g+1)^3$. Now
\[
   4(6g+5)(7g+1)+10(g+1)^2<5(7g+1)^2 ,
\]
since the difference is $67g^2-114g-25>0$ for $g\ge2$.
It follows that $4ns+b^2<bs^2$. Apply
Proposition~\ref{prop:count} on the remaining $n$ coordinates.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:even}]
Write $u=\lceil\Phi_m(r,d)\rceil$ and use
$b=\min\{d,u^m\}$ of the balanced terms on a diagonal of length
$n=r-d+b$. Spend the other $d-b$ terms deleting the remaining
coordinates. If $b=d\ge1$ then
$n/b=r/d\le2u^{m-1}$. If $b=u^m$ then
$n/b=1+(r-d)/u^m\le2u^{m-1}$. Thus at $s=8mu$,
\[
        2mns+b^2\le b\big(4mu^{m-1}s+u^m\big)<bs^m .
\]
This proves the result by Proposition~\ref{prop:count}.
\end{proof}

In particular a single product on a balanced cut can reduce
the subrank from $r$ to order $r^{1/(m-1)}$ for $m>2$.
In order four, a single such product always leaves a positive
fraction of the diagonal.

\subsection*{A sharp leading constant for one product}

There is an explicit perturbation attaining the leading constant
when $k=4$ and $d=1$. Write
\[
   P_r=\left(\sum_i e_i\otimes e_i\right)
              \otimes\left(\sum_j e_j\otimes e_j\right).
\]

\begin{proposition}\label{prop:half}
Over every field, if $s=\Q(\D_r+P_r)$, then
\[
 \lfloor r/2\rfloor\le M_{\F}(r,1)\le
 M_{\F}^{12\mid34}(r,1)\le s,\qquad
             (2s-r-1)_+^2+s\le r+1 ,
\]
where $x_+=\max\{0,x\}$. In particular both minima are
$r/2+O(\sqrt r)$, uniformly in the field.
\end{proposition}
\begin{proof}
A slice costs at most one label. For a product $X\otimes Y$
of two matrices put $h=\lfloor r/2\rfloor$. Choose $J$ indexing
$\min\{h,\rk X\}$ independent columns of $X$ and $I$ disjoint
from $J$ of size $h$. At the last two modes project onto $I$.
We need two $h$-by-$r$ matrices $A,B$ with invertible restrictions
to $I$ and $AXB\tpose=0$.

If $\rk X<h$, each chosen column at $I$ is a combination of
those at $J$. Correct the coordinate rows of $B$ on $J$ so that
$XB\tpose=0$. Take $A$ to be the projection onto $I$.
Otherwise choose $A$ so that both $A_{:,I}$ and $AX_{:,J}$
are invertible. Indeed the two maps on row vectors given by
restriction to $I$ and multiplication by $X_{:,J}$ are onto.
Their kernels have a common complement. To see this, choose
bases $u_i,v_i$ of the respective complements of the intersection
in the two kernels. Use the $u_i+v_i$ together with a basis
of a complement to the sum of the kernels. Take the resulting
basis as rows of $A$. Now correct $B$ on $J$ to obtain
$AXB\tpose=0$. Inverting the restrictions on $I$ recovers
the desired diagonal.

For the obstruction let $A,B,C,D$ extract $\D_s$ from
$\D_r+P_r$. Put $U=AB\tpose$, $V=CD\tpose$ and
$m=\min\{\rk U,\rk V\}$. Each map has rank $s$, so
$m\ge2s-r$. Flatten on $13\mid24$. The original diagonal
contributes a matrix of rank at most $r$, whence
\[
   \rk(D_s-U\otimes V)\le r,\qquad
   D_s=\sum_{i=1}^s(e_i\otimes e_i)(e_i\otimes e_i)\tpose .
\]
For two matrices $L,H$ of the same shape,
\[
 \rk(L-H)\ge\rk L+\rk H
   -\dim(\operatorname{col}L\cap\operatorname{col}H)
   -\dim(\operatorname{row}L\cap\operatorname{row}H).
\]
Indeed on $\ker(L-H)$ the map $x\mapsto Lx$ takes values
in the column intersection and has kernel $\ker L\cap\ker H$,
whose codimension is the dimension of the sum of the row spaces.

The column intersection for $D_s,U\otimes V$ has dimension at
most $m$. Identify vectors with matrices. On diagonal matrices
the map taking row sums is injective, and on the column space
of $U\otimes V$ it takes values in $\operatorname{col}U$.
Column sums give the second bound using $V$. Transposing gives
the same bound for the row intersection. Thus
$r\ge s+m^2-2m$, which implies the claim.
\end{proof}

\subsection*{Integer examples}
The table minimizes \eqref{eq:integer} over $b$, also allowing
deletion alone. The entries are bounds on a minimum. They do
not come from a search over restrictions.
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{r r|r r r}
 r & d & g & \text{upper bound}& b\\ \hline
 64&8&7&32&8\\
 1000&100&9&42&99\\
 65536&256&255&1024&256\\
 1000000&10000&99&423&9989\\
 1000000&999216&9&25&270
\end{array}
\]
In the last row, spending many of the terms on deletion is
essential to this calculation.

\section{A perturbation chosen before the input}\label{sec:uniform}

In Proposition~\ref{prop:count} the perturbation can depend on
the input. We now choose a single perturbation and then allow
an arbitrary input of bounded ordinary tensor rank. Write
$\mathrm R(T)$ for the least number of simple tensors summing to
$T$. A \emph{compression of size $s$} applies $k$ matrices with
$s$ rows, all of full row rank. We denote this operation by $C$.

Fix $k\ge4$, a nonempty family $\mathcal A$ of allowed cuts and
\[
 a=\max_{A\mid A^c\in\mathcal A}\min\{|A|,|A^c|\}\ge2,
 \qquad b=k-a .
\]
Call a sum of at most $d$ products on these cuts admissible.
For $1\le u\le r$ and $d\ge1$ define
\[
 U(r,d,u)=\min_{E\ \mathrm{admissible}}
       \max_{\mathrm R(T)\le u}\Q(T+E),\qquad
 W(r,d)=\max\left\{\left(\frac r{d+1}\right)^{1/(a-1)},
                                      r^{1/(k-1)}\right\}.
\]
All $k$ factors have dimension $r$. When $d=0$ the value of $U$
is $u$.

\begin{theorem}\label{th:uniform}
Over every field, uniformly in $d\ge1$ and $1\le u\le r$,
\[
                U(r,d,u)\asymp_k\min\{u,W(r,d)\}.
\]
For the upper bound a single cut of sizes $a,b$ suffices.
For the lower bound one can choose the input after finding a
compression that annihilates the perturbation.
\end{theorem}

For instance, when $k=4$ and $u=r$, the answer is of order
$\max\{r/(d+1),r^{1/3}\}$ even for $d\ge r$. At that budget an
error tailored to a particular diagonal can cancel it completely.

\begin{lemma}\label{lem:box}
Every admissible $E$ has a compression $C$ of size $s$ with
$C(E)=0$ whenever
\[
                  s+\min\{d s^{a-1},s^{k-1}\}\le r.
\]
\end{lemma}
\begin{proof}
For the first bound choose a shorter side of each product,
breaking ties arbitrarily. In increasing order of the modes,
annihilate the chosen factors whose last mode is the current
one. Earlier rows impose at most $d s^{a-1}$ homogeneous
linear constraints on each row here. There are $s$ independent
solutions. For the second bound choose the first $k-1$ matrices
of full row rank arbitrarily. At the last mode annihilate the
at most $s^{k-1}$ vectors produced by their rows.
\end{proof}

Given such $C$, lift $\D_s$ by a right inverse of each matrix.
This gives a tensor $T$ with $\mathrm R(T)\le s$ and
$C(T+E)=\D_s$. For $s\le W(r,d)/2$ one of the two bounds in
Lemma~\ref{lem:box} holds. Taking integer parts and capping
at $u$ proves the lower bound, since one label is always
available by taking $T=0$ for $E\ne0$ and $T=\D_1$ otherwise.

\begin{proposition}\label{prop:uniform}
On a prescribed cut of sizes $a\le b$, there exists an error
of flattening rank at most $d$ such that
$\Q(T+E)<s$ simultaneously for every $T$ of rank at most $u$
if either of the following holds:
\begin{align}
 a=b,\qquad &d s^a>k(r+u)s+d^2 ,\label{eq:uni1}\\
 a<b,\qquad &d s^a>k(r+u)s,\qquad s^b\ge s^a+d+1 .
 \label{eq:uni2}
\end{align}
The conclusion remains true with $\D_s$ replaced by any one
prescribed target of size $s$, provided all maps have full row
rank.
\end{proposition}
\begin{proof}
For a proposed compression record its $krs$ entries. The
compressed input can be described by $u$ simple tensors of
side $s$, using only $kus$ further entries. These data prescribe
the compressed error. When $a=b$ the proof of
Proposition~\ref{prop:count} now applies with this additional cost.

For $a<b$ put $L=s^a$ and $H=s^b$. After compression the two
factor matrices $X,Y$ have $L,H$ rows respectively, and $d$
columns each. We bound the cost of prescribing $XY\tpose$.
Over an infinite field put $h=\rk Y$. A choice of $h$ basis
columns of $Y$ and the expansions of the others use at most
$hH+h(d-h)$ entries. Given these, $X$ uses at most $(d-h)L$
entries. The saving from the original $d(L+H)$ entries is
\[
                  dL+(d-h)(H-L-h)\ge dL.
\]
Full row rank of the compression preserves this saving after
accounting for the kernels, exactly as in
Proposition~\ref{prop:count}.

Over a field with $q$ elements take independent uniform matrices
before compression. For fixed maps the compressed $X,Y$ are
again independent uniform matrices. Conditional on $Y$, the
probability of the prescribed product is at most $q^{-L\rk Y}$.
For the expectation use
\[
 \mathbb E\,q^{L(d-\rk Y)}
       =\sum_{B\in\F^{d\times L}}\Pr[YB=0]
       \le\sum_{j=0}^{\min(d,L)} q^{(d+L-H)j}<2 .
\]
Indeed a matrix of rank $j$ factors through $j$ columns, and
each row of $Y$ annihilates it with probability $q^{-j}$.
The union bound gives a probability strictly less than
$2q^{k(r+u)s-dL}\le1$. Finally a restriction to $\D_s$ always
uses full row rank at every mode.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:uniform}]
Put $z=\lceil W(r,d)\rceil$, $e=\min(d,z^b)$ and $s=10kz$.
Then $r/e\le2z^{a-1}$, using the first term of $W$ if $e=d$
and the second otherwise. In particular
\[
              k(r+u)s/e\le4kz^{a-1}s<s^a/2 .
\]
When $a=b$ we have $e\le z^a<s^a/2$. When $a<b$ we have
$s^b\ge s^a+e+1$. Proposition~\ref{prop:uniform} applies with
budget $e$. Also $E=0$ gives the upper bound $u$.
\end{proof}

A second interpretation is useful. For $r\ge2$ the least,
over admissible $E$, of the largest size of a compression
sending $E$ to zero has order $W(r,d)$. Use Lemma~\ref{lem:box}
and Proposition~\ref{prop:uniform} with zero target and $u=0$.
In fact, under the same inequalities with arbitrary $u$, one
can ensure that \emph{every} such compression has ordinary rank
greater than $u$ on the error. Otherwise lift a decomposition
of the negative compressed error using right inverses.

Here is a four-site integer version. Take all seven cuts,
$r\ge2$, $1\le u\le r$ and any $d\ge0$. Write
\[
 g_*=\max\{s\in\mathbb N:s(d+1)\le r
                         \ \text{or}\ s+s^3\le r\}.
\]
Then, with $U^{\mathrm{fix}}$ denoting the same minimum on one
two-pair cut, we have
\begin{equation}\label{eq:thirteen}
 \min\{u,g_*\}\le U(r,d,u)\le U^{\mathrm{fix}}(r,d,u)
                  \le\min\{u,13g_*\}.
\end{equation}
Indeed the lower bound follows from Lemma~\ref{lem:box}.
For the upper bound let $g=g_*$ and assume $u>13g$. Then
$r<(g+1)(d+1)$ and $r\le g+(g+1)^3$, so $g\ge2$ and $d\ge7$.
Put $e=\min(d,(g+1)^2)$. The two bounds on $r$ give
$6r<(7g+6)e$. Since
\[
  6(13g+1)^2-8(7g+6)(13g+1)-6(g+1)^2
                          =8(g-2)(35g+3)\ge0,
\]
we have $4(r+u)(13g+1)+e^2<e(13g+1)^2$.
Use \eqref{eq:uni1} and the bound obtained by taking $E=0$.

\section{Direct sums with a constrained summand}\label{sec:activation}

For a fixed summand $B$, the largest possible increase
$\Q(A\oplus B)-\Q(A)$ is its slice rank \cite[Eq.~(1.2)]{Direct}.
Here we also bound $\Q(A)$ in advance. For $d,q\ge1$ let
$H_{\F,m}(d,q)$ be the supremum of $\Q(A\oplus B)$ for
order-$2m$ tensors with $\Q(A)\le q$ and $B$ a sum of at most
$d$ products on balanced cuts. The dimensions are unrestricted.

\begin{corollary}\label{cor:activation}
Uniformly in the field,
\[
 H_{\F,m}(d,q)\asymp_m
     \min\{d q^{m-1},\ d+q^{2m-1}\}.
\]
The lower bound holds with one fixed cut for $B$. In order four
the upper bound holds for arbitrary $\pr(B)\le d$.
\end{corollary}
\begin{proof}
If $A\oplus B$ yields $\D_r$, the image of $A$ is a diagonal
of length $r$ plus the negative of the image of $B$. For
$r>d$, Theorems~\ref{th:four} and \ref{th:even} give the upper
bound. For $r\le d$ it is automatic.

Conversely every decomposition $\D_n=(\D_n+E)+(-E)$ gives
a restriction from the direct sum of the two tensors by adding
the two coordinate spaces at each mode. We may always get
$d$ labels from $B$ alone, which suffices for bounded $q$.
For $q\ge 16m$ put
\[
 b=\min\{d,\lfloor q^m/4\rfloor\},\qquad
 n=\left\lfloor\frac{b q^{m-1}}{8m}\right\rfloor.
\]
Then $2mnq+b^2<bq^m$. Proposition~\ref{prop:count} gives
an $E$ of flattening rank at most $b$ with $\Q(\D_n+E)<q$.
Use $-E$ as part of $B$, adding an independent diagonal of size
$d-b$ to $B$. This gives $n+d-b$ labels. If $b=d$ the term
$n$ has order $d q^{m-1}$. Otherwise $n$ has order
$q^{2m-1}$, and we also have the separate bound $d$.
\end{proof}

The next two sections require additional structure on the
summand. Low rank in a flattening alone permits arbitrary
matrices in the rank decomposition. In a word of a network
tensor the same local map recurs across many such matrices.

\section{Perturbations from shared indices}\label{sec:blocks}

We return to four sites and an infinite field. Fix positive
integers $R,q,J$. Put
\[
                   p=Rq,\qquad D=q^2,\qquad M=JD .
\]
For each $w\in[J]$ take four $r$-by-$p$ matrices $X_w,Y_w,Z_w,V_w$,
whose columns are indexed by $[R]\times[q]$. Form the $r^2$-by-$D$
matrix
\[
   L(X,Y)_{(i,j),(a,b)}
          =\sum_{u=1}^R X_{i,(u,a)}Y_{j,(u,b)} .
\]
Concatenate the $J$ left matrices $L(X_w,Y_w)$ and the $J$ right
matrices $L(Z_w,V_w)$ to obtain $A,B$. For a prescribed permutation
matrix $\Pi$ of size $M$, the flattening of the error is
\begin{equation}\label{eq:structured}
                         E_{12\mid34}=A\Pi B\tpose .
\end{equation}
There are at most $M$ products across this cut. The permutation
will exchange two of the four crossing indices within each block.

\begin{theorem}\label{th:structured}
If
\begin{equation}\label{eq:price}
          sJp>8rs+4J(p^2+D+M),
\end{equation}
then there are choices of the four families in \eqref{eq:structured}
over $\F$ for which $\Q(\D_r+E)<s$.
\end{theorem}

The cost $p^2+D+M$ is paid once per block on each side in the
parameter count below. The important feature is that a large
defect of the column rank produces an equation of large matrix
rank on the local variables of the same block.

\begin{lemma}\label{lem:localrank}
Let $\mathcal U$ be a space of $q$-by-$q$ matrices of dimension
$e$ over an infinite field. It contains a matrix of rank at least
$e/(2q)$. Further, for a fixed $p$-by-$p$ matrix $C$ of rank $k$
and a prescribed matrix $H$, the pairs of $s$-by-$p$ matrices
$X,Y$ satisfying $XCY\tpose=H$ require at most
\[
                       2sp+p^2-sk
\]
parameters over any field containing $C,H$.
\end{lemma}
\begin{proof}
For the first assertion a weaker version of the bounded-rank
estimate of Flanders \cite{Flanders} suffices. Take a combination
of a basis with
independent indeterminate coefficients. If it has rank $h$,
a factorization through dimension $h$ shows $e\le2qh$, since
the coefficients are recovered by a linear map. A nonzero
minor remains nonzero somewhere over the base field.

For the second, let $h=\rk(CY\tpose)$ and record a $p$-by-$p$
matrix $P$ with kernel $\operatorname{im}(CY\tpose)$.
Since $\rk(PC)\ge k-h$, the system $PCY\tpose=0$ leaves at
most $s(p-k+h)$ free coordinates in $Y$. Once $Y$ is fixed,
at most $s(p-h)$ coordinates are needed in $X$. Including $P$
gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:structured}]
As in Proposition~\ref{prop:count}, it suffices to rule out
a solution in an extension field for $4Jrp$ independent entries.
Suppose four maps of size $s$ by $r$ give a restriction. Record
their $4rs$ entries. The maps have full row rank.
For the rest of the proof use $A,B,X_w,Y_w,Z_w,V_w$ for the
matrices after these maps. Thus the local matrices have $s$
rows. The maps prescribe
\[
             A\Pi B\tpose=H,
\]
where $H$ is the difference between the requested diagonal and
the compressed original diagonal. Write $a=\rk A$, $b=\rk B$,
$c=\rk H$. Since $\Pi$ is invertible, $a+b\le c+M$.

On the left start with the column space of $H$.
Adjoin the columns of $A$ one block at a time. On the right
start with zero and do the same for $B$. If the dimension
increases by $D-e$ at one step, the combinations of the new
columns lying in the preceding space form a space of dimension
$e$. The total of these dimensions over both sides is
\[
                (M+c-a)+(M-b)\ge M.
\]
Here the initial space on the left is contained in the final
one, which is essential to the count.

At a left step regard the coefficient vector of a combination
as a $q$-by-$q$ matrix $U$. By Lemma~\ref{lem:localrank} we may
choose one of rank at least $e/(2q)$. Its combination, written
as an $s$-by-$s$ matrix, is
\[
                         X_w (I_R\otimes U)Y_w\tpose.
\]
Record the $D$ entries of $U$ and at most $M$ coefficients
expressing this matrix in the preceding space. A basis can
be chosen from earlier columns and the columns of $H$, whose
entries are known at this stage. Using the second part of
Lemma~\ref{lem:localrank} with $k=R\rk U$ and adding back
the $2(r-s)p$ parameters in the kernels of the two site maps
costs at most
\[
                     2rp+p^2+D+M-sk
\]
parameters for the original pair. The argument for a right
step uses the columns of $B$ in their original order.
Since $\sum k\ge RM/(2q)=Jp/2$, the entire list has length
at most
\[
             4rs+4Jrp+2J(p^2+D+M)-sJp/2 .
\]
Condition \eqref{eq:price} makes this less than $4Jrp$.
The specialization argument of Proposition~\ref{prop:count}
finishes the proof.
\end{proof}

\section{A sharp exponent for four-site networks}\label{sec:dual}

For the particular permutation in a four-site network we can
go considerably further. We prove a bound for a prescribed
output of the network. It holds over every field. In the
application, the subrank after deletion will have the smallest
possible order allowed by geometric rank.

Consider the complete graph on $0,1,2,3$ with indices
$a,d\in[R]$ on $01,23$ and indices $x,b,c,u\in[h]$ on
$02,03,12,13$ respectively. Write
\[
                  L=Rh,\qquad p=Rh^2=Lh .
\]
For four arrays with $s$ rows and $p$ columns define
\begin{equation}\label{eq:net}
 \Gamma(X,Y,Z,V)_{ijkl}=
       \sum_{a,d,x,b,c,u} X_{i,axb}Y_{j,acu}Z_{k,dxc}V_{l,dbu}.
\end{equation}
The order of each column label specifies all its incident
indices. The following bound applies to $J$ independent copies.

\begin{theorem}\label{th:fiber}
Let $s\ge1024p$, $32JL^2\ge s^2$ and fix a tensor $H$ of side $s$.
Put $D_*=\min(s^4/1024,Jsp/512)$. Consider the equation
\begin{equation}\label{eq:fiber}
                 \sum_{w=1}^J\Gamma(X_w,Y_w,Z_w,V_w)=H .
\end{equation}
\begin{enumerate}
\item Over any field containing the entries of $H$, a solution
in any extension has transcendence degree at most $4Jsp-D_*$
over that field.
\item Over a field of $q$ elements, independent uniform choices
of the $4J$ arrays solve the equation with probability at most
$2q^{-D_*}$.
\end{enumerate}
\end{theorem}

Up to constants the saving cannot exceed either $s^4$ or
$Jsp$. There are $s^4$ output entries, and setting all $X_w$
equal to zero realizes the zero output.

\subsection*{A rank estimate modulo a subspace}

For $s$-by-$p$ matrices $Y,V$, write their columns as
$y_{\alpha u},v_{\beta u}$ with $\alpha,\beta\in[L]$ and
$u\in[h]$. Form $L^2$ matrices of size $s$,
\[
                B_{\alpha\beta}=\sum_u
                       y_{\alpha u}v_{\beta u}\tpose .
\]
In parameter counts, the ground field contains all data already
specified. A subspace over this field is extended by scalars as
needed. A saving of $b$ parameters for a list of $m$ entries
means that its transcendence degree is at most $m-b$.

The following elementary observation will be used twice.
Let $U$ be a subspace of the $m$-by-$n$ matrices, and let
$v\in\F^n$. Adjoining the matrices $xv\tpose$ with $x\in\F^m$
raises the dimension by $\rho$. If $\ell=m-\rho>0$, the vector
$v$ belongs to one of at most $m$ subspaces defined by $U$,
of dimension at most $\dim U/\ell$.
Indeed let $U_i$ be the space of $i$th rows of matrices in
$U$ with rows $1,\ldots,i-1$ zero. Then
$\sum_i\dim U_i=\dim U$. The space of $x$ with $xv\tpose\in U$
has dimension $\ell$. Its echelon form gives $\ell$ distinct
leading positions $i$, and at each such position $v\in U_i$.
This proves the observation over any field extension.

Process a succession of such vectors, enlarging $U$ at each
step. If $d$ entries suffice for the current vector, we can
arrange
\begin{equation}\label{eq:step}
                md\le n\rho+\dim U .
\end{equation}
In fact $d\le n$ and $(m-\rho)d\le\dim U$. Over a finite
field, for a given $\rho$, there are at most $m q^d$ choices
for the vector, with the previous vectors specified.

\begin{lemma}\label{lem:expand}
Let $s\ge1024p$ and let $D$ be a subspace of $s$-by-$s$
matrices of dimension at most $s^2/64$. If the $B_{\alpha\beta}$
span a space of dimension less than $L^2/4$ modulo $D$, then
$Y,V$ save at least $sp/64$ parameters. Over a finite field
the probability of this event is at most $q^{-sp/64}$.
\end{lemma}
\begin{proof}
For a $p$-by-$s$ matrix $T$ define
\[
         \Psi_Y(T)=YT\pmod D,\qquad f=\rk\Psi_Y .
\]
Process the $p$ columns of $Y$, adjoining all products of
each column with arbitrary rows, starting at $D$.
Use \eqref{eq:step} after transposing. The dimension increases
by $f$ in total, and never exceeds $s^2/64+sp$.
Thus $Y$ can be recorded using at most
\[
                  f+sp/64+p^2
\]
entries.

Now identify the domain of $\Psi_Y$ with the $L$-by-$(hs)$
matrices by grouping the row index as $(\alpha,u)$.
Start at $U=\ker\Psi_Y$, of dimension $sp-f$.
Process the $L$ vectors $(v_{\beta u})_{u\in[h]}$ of length $hs$.
Adjoining all outer products of a vector in $\F^L$ with this
vector adds precisely the span of the $B_{\alpha\beta}$ for
the current $\beta$, modulo what was previously present.
To see this, take the first vector to be the $\alpha$th basis
vector and apply $\Psi_Y$. Write $g$ for the total increase.
The dimension never exceeds $sp-f+L^2$, so \eqref{eq:step}
records $V$ using at most
\[
                    hs\,g/L+sp-f+L^2
\]
entries. The two occurrences of $f$ cancel. For $g<L^2/4$
the total is at most
$5sp/4+sp/64+p^2+L^2\le 3sp/2$.

Over a finite field sum over possible dimension increments
and possible leading positions. The extra factor is at most
$[s(s+1)]^{p+L}\le q^{sp/4}$ for $s\ge1024$.
This yields both stated estimates, with slack.
\end{proof}

\subsection*{Dual tensors}

Pair the output in \eqref{eq:net} with a tensor $W$ of side
$s$ by the coordinatewise dot product. Fix $Y,V$, put
$\alpha=(a,c),\ \beta=(d,b)$, and define a square matrix of
size $sL$ by
\begin{equation}\label{eq:test-matrix}
 M(W;Y,V)_{(i,a,b),(k,d,c)}=
           \sum_{j,l} W_{ijkl}(B_{(a,c),(d,b)})_{jl}.
\end{equation}
The placement of $b,c$ in this formula matters. After ordering
by $x$, the bilinear form in $X,Z$ has $h$ identical blocks
$M(W;Y,V)$. In particular it vanishes for all $X$ precisely
when all $h$ columns obtained by grouping $Z$ by $x$ are in
the kernel of $M$.

Let $K=\lfloor s^2/(64L^2)\rfloor$. Call $W$ exceptional
if there are $K$ pairs $Y,V$ such that each pair adds at least
$L^2/4$ dimensions to the span of the preceding matrices $B$
and each matrix $M$ has rank at most $sL/32$. We allow witnesses
in the extension field in a transcendence degree argument,
and use witnesses in the finite base field when counting.

\begin{lemma}\label{lem:exceptional}
An exceptional $W$ saves at least $s^4/1024$ parameters.
The fraction of exceptional tensors over a finite field is at
most $q^{-s^4/1024}$.
\end{lemma}
\begin{proof}
Record the $K$ pairs, using $2Ksp$ entries. Record also the
$K$ matrices $M$ by rank factorizations, using at most
$Ks^2L^2/16$ entries. For each $(i,k)$ the recorded data
specify the evaluations of $(W_{ijkl})_{j,l}$ on a space
of dimension at least $KL^2/4$, by \eqref{eq:test-matrix}.
Thus the total saving is at least
\[
      K\left(s^2L^2/4-2sp-s^2L^2/16\right)
                  \ge Ks^2L^2/8\ge s^4/1024 .
\]
Here $2sp\le s^2L^2/64$ and $KL^2\ge s^2/128$. Over a finite
field count the possible records and then the solutions of the
linear systems. Choosing witnesses need not be unique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fiber}]
Fix all $Y_w,V_w,Z_w$. Let $\Lambda$ be the linear map taking
the list $(X_w)_w$ to the left side of \eqref{eq:fiber}, and
let $a_0$ be its rank. We first bound the incidence condition
\[
                       W\perp\operatorname{im}\Lambda .
\]
For exceptional $W$ we have already saved $s^4/1024$ parameters
in the joint list $W,(Y_w,V_w,Z_w)_w$.

Otherwise process the $J$ blocks in order. Keep a block when
its $B$ matrices add at least $L^2/4$ dimensions to the span
from previously kept blocks and $\rk M\le sL/32$. At every
step the span has dimension at most $KL^2\le s^2/64$, since
fewer than $K$ blocks can be kept. In each block not kept
there are two possibilities. A small increase in dimension
saves at least $sp/64$ parameters by Lemma~\ref{lem:expand}.
If instead $\rk M>sL/32$, the incidence condition on $Z_w$
saves at least $h sL/32=sp/32$ entries. There are at least
$J/2$ blocks not kept, because $2K\le J$. Their savings add
by conditioning on $W$ and the earlier blocks. In the finite
case, given a nonexceptional $W$, the conditional probability
of a block not kept and satisfying the incidence condition is
at most $q^{-sp/64}+q^{-sp/32}\le q^{-sp/128}$. Summing over
possible sets of such blocks costs at most $2^J$. Thus for
independent uniform $W,Y_w,V_w,Z_w$ the incidence probability is
at most
\[
               q^{-s^4/1024}+2^J q^{-Jsp/256}
                       \le 2q^{-D_*}.
\]

For fixed $Y_w,V_w,Z_w$ the probability that $\Lambda(X)=H$
is at most $q^{-a_0}$, precisely the probability that a uniform
$W$ annihilates the image. Averaging gives the second assertion.
For the first assertion adjoin to the field of the solution
a generic element $W$ of this annihilator by taking $s^4-a_0$
new independent coefficients in a basis. Write $P$ for the
list $(Y_w,V_w,Z_w)_w$. The incidence estimate just proved
in parameters gives
\[
    \operatorname{trdeg}(P)+s^4-a_0
       =\operatorname{trdeg}(P,W)\le3Jsp+s^4-D_* .
\]
A basis can be chosen over the field of $P$. Given $P$, a
solution in the $X_w$ uses at most $Jsp-a_0$ parameters.
Adding gives the first assertion.
\end{proof}

\begin{corollary}\label{cor:sharpnet}
Suppose $r\ge (16p)^3$, $Jp\ge2^{16}r$, and put
\[
                s=64\lceil r^{1/3}\rceil,\qquad
                m=\lfloor(r/2)^{1/3}\rfloor .
\]
There are $J$ choices of the four arrays in \eqref{eq:net},
now with $r$ rows, whose sum $E$ satisfies
\[
           \Q(T+E)<s\qquad\text{for every }\mathrm R(T)\le r .
\]
There is also a single compression $C$ of size $m$ with
$C(\D_r)=0$ and $C(E)=\D_m$. In particular
\[
  m\le\min\{\Q(E),\Q(\D_r+E)\}
    \le\max\{\Q(E),\Q(\D_r+E)\}<s .
\]
\end{corollary}
\begin{proof}
Reserve $m$ of the $J$ blocks. Put $J'=J-m$.
Since $mp\le r$, we have $J'p\ge65535r$. Use the first $J'$
blocks to obtain $E_0$ satisfying
\[
             \Q(T+E_0)<s\qquad(\mathrm R(T)\le r+m).
\]
Indeed this is automatic for $s>r$. Otherwise, any restriction
to $\D_s$ uses four full row rank matrices. As in
Proposition~\ref{prop:uniform}, their entries and a decomposition
of the compressed input use at most $12rs$ scalars. They prescribe
the compressed network output. We have $s\ge1024p$,
$s^2\le 2^{14}r^{2/3}\le32J'L^2$ and $D_*\ge127rs$
with $J'$ in place of $J$.
Over a finite field the compressed arrays are independent uniform
for fixed maps, so Theorem~\ref{th:fiber} and a union bound
give probability at most $2q^{12rs-D_*}<1$.
Over an infinite field take $4J'rp$ independent entries for the
original arrays. Over the field of the recorded scalars the
compressed arrays use at most $4J'sp-D_*$ parameters. Adding
back $4J'(r-s)p$ kernel coordinates contradicts independence.
Specialize as in Proposition~\ref{prop:count}.

At the first two sites project onto disjoint sets of $m$
coordinates, killing $\D_r$. At the third use either of these
two projections. At the fourth annihilate the at most $m^3$
resulting vectors of $E_0$ with $m$ independent rows. This is
possible since $m+m^3\le r$. The resulting compression $C$
annihilates both $\D_r$ and $E_0$. Lift $\D_m$ using right
inverses to get a tensor $P$ of rank at most $m$. Each reserved
block can supply a simple tensor by fixing all its edge values.
Set $E=E_0+P$. The assertion follows by applying the bound
for $E_0$ to $T+P$.
\end{proof}

\section{Cancellation in a fixed tensor power}\label{sec:words}

We give an application to the four-site tensor supply studied in
\cite{Tree,Removal}. Number the sites $0,1,2,3$.
A letter on $ij$ places $\sum_{x=1}^8 e_x\otimes e_x$ on those
sites and scalars at the others. Take the direct sum of eight
letters on each of $01,23$ and two on each of $02,03,12,13$.
A word in the $n$th power selects one of the $24$ letters in
each position. Every site sees the word. For a word $w$ write
$e_{ij}(w)$ for the edge counts, so that $i,j$ share an index
of size $8^{e_{ij}(w)}$. The rank of a cut is $8$ to the power
of the number of letters crossing it. Denote the minimum of
the seven cut ranks by $c(w)$ and put $K_n=\sum_w c(w)$.

Four linear maps on the power specify four maps on each of
these summands, with a common output space. Their output tensor
is the sum over all word outputs. Deleting words from these
fixed maps subtracts the corresponding outputs. Further linear
maps may be applied to the four output spaces.

\subsection*{Two words already suffice}

Write $w(a,b,c)$ for one word, in the indicated order, consisting
of $a$ letters on $01$, $b$ on $02$ and $c$ on $23$. The two
outer indices have sizes $8^a,8^c$ and the middle index has
size $8^b$. When $r\le\min(8^a,8^c)$, this word can produce
\emph{any} tensor of side $r$ whose $01\mid23$ flattening has
rank at most $8^b$. Indeed write that flattening as $XY\tpose$
with $8^b$ columns in each factor. Sites $1,3$ pass the first
$r$ values of their private indices $j,l$ to the output, killing
the other values. For middle index $p$ the entries used by
sites $0,2$ are $X_{(i,j),p}$ and $Y_{(k,l),p}$. Summing gives
the required tensor. In particular, if $b\le\min(a,c)$ the
subrank of the word is exactly $8^b$ by the middle cut.
The joint optimum of two distinct words satisfying this condition
is the sum of the two middle cut ranks. Use disjoint labels for
attainment and flatten the entire sum for the upper bound.

\begin{proposition}\label{prop:two}
The following statements concern the subranks of \emph{fixed
outputs} of two words and the subrank of their sum.
\begin{enumerate}
\item Over $\mathbb Q$, the words $w(2,1,1),w(3,0,1)$ admit
outputs of subranks $4,1$ whose sum is $\D_7$. Their unrestricted
joint optimum is $9$.
\item Over every field, let $t\ge1$, $h=8^t$ and $r=h^3-h^2$.
The words $w(3t,3t,3t),w(4t,2t,3t)$ admit outputs of subrank
less than $9h$ each whose sum is $\D_r$. Their unrestricted
joint optimum is $h^3+h^2$.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first assertion take $\D_7+P_7$ and $-P_7$. Their middle
cut ranks are at most $8,1$. Their entries at $(0,0,1,1)$, now
numbering coordinates from zero, are $1,-1$. The second has
subrank one. Proposition~\ref{prop:half} rules out $s\ge5$
for the first, since at $s=5$ its left side is $9>8$.
To obtain four labels, send $e_i$ to $e_{i\bmod 4}$ at all
sites, inserting a minus sign for $i\ge4$ at sites $1,3$.
The diagonal contributes weights $2,2,2,1$. Each pair in $P_7$
leaves only its term at label $3$. Thus the result is $2\D_4$,
and division by two at one site finishes the extraction.

For the second assertion, $d=h^2$ and $s=9h$ satisfy
$8rs+d^2<ds^2$. Use Proposition~\ref{prop:uniform} with
$u=r$ on the middle cut. Both $\D_r+E$ and $-E$ have subrank
less than $s$, by taking inputs $\D_r,0$ and absorbing the
sign in one map. Their flattening ranks are at most
$r+d=h^3$ and $d=h^2$, so the indicated words realize them.
\end{proof}

In the second case the fixed sum attains the fraction
$(h-1)/(h+1)$ of the unrestricted optimum. The exponent in
the separate bound is sharp up to constants. If $T_1+T_2=\D_r$,
the two zero loci defining geometric rank have intersection in
the zero locus for the diagonal. They are cones through the
origin. The dimension inequality for their intersection gives
$r\le\gr(T_1)+\gr(T_2)$, so \cite[Theorem~1.3]{CY} forces at
least one subrank to be $\gg r^{1/3}$. These examples show
why adding the subranks of the individual images can fail badly.
The original two word spaces themselves still have additive
subrank.

\subsection*{Deletion at the exponential scale}

\begin{theorem}\label{th:deletion}
For every infinite field and every integer $t\ge16$ put
\[
  a=t^2,\qquad n=8a,\qquad
  J=8^{12a-24t},\qquad r=8^{16a-26t-2}.
\]
There are four linear maps on this power giving $\D_r$ and a
set $\mathcal B$ of $J$ words such that
\begin{equation}\label{eq:deletion}
   \sum_{w\in\mathcal B}c(w)\le 64\cdot8^{-2t}r,\qquad
   \Q\left(\sum_{w\notin\mathcal B}\text{output of }w\right)<J .
\end{equation}
All retained words outside $\mathcal B$ with nonzero output have
the same six edge counts. In each such source word, every
singleton cut and the cut $01\mid23$ attain the minimum cut rank.
\end{theorem}

Here $J/r=8^{-4a+2t+2}$, while $r=64^n\,2^{-O(\sqrt n)}$.
Thus the phenomenon occurs at the exponential scale of the
known lower construction. It concerns the image of the retained
words under the specified maps. Reoptimizing on the original
word spaces is a different operation. In the construction below
one can in fact recover all $r$ labels by reoptimizing.

\begin{proof}
In the order $01,02,03,12,13,23$ we need two types,
\[
 \begin{array}{c|rrrrrr}
             &01&02&03&12&13&23\\ \hline
 \text{central}&2a&a&a&a&a&2a\\
 \text{deleted}&2a+2t&a-t&a-t&a-t&a-t&2a+2t .
 \end{array}
\]
Each has at least $8^{12a-3t}$ words. Indeed for
$(A,B,B,B,B,A)$ with $2A+4B=n$ the count is
\[
   \binom n{4B} 8^{2A}2^{4B}\binom{2A}A
       \binom{4B}{2B}\binom{2B}B^2 .
\]
Bound the first binomial from below by $\binom{8B}{4B}$ and
use $\binom{2u}u\ge 2^{2u}/(2u+1)$ on all five. The result
is at least $2^{8A+20B}/(8a+1)^5$. As $8t^2+1\le2^t$
for $t\ge16$, the claim follows.

\emph{The perturbation.}
Use $J$ central words and $J$ words of the second type.
On each word keep the same active subspace, using indices
of size $R=8^{2a}$ on $01,23$ and size $h=8^{a-t}$ on the
four other edges. Fix all unused digits. Set $q=h^2$,
$p=Rq$ and $D=q^2$. At site $0$ the two crossing indices
are $(x,y)$, and at site $1$ they are $(z,u)$. Sites $2,3$
receive $(x,z),(y,u)$ respectively. Hence this word produces
exactly a block of \eqref{eq:structured} with permutation
\[
                 ((x,y),(z,u))\longmapsto ((x,z),(y,u)).
\]
The matrices within and across the blocks can be arbitrary.

We have $Jp=64r$, $D\le p/64$ and $J\ge64p$.
These inequalities imply \eqref{eq:price} for $s=J$.
Apply Theorem~\ref{th:structured} to choose the maps giving
an error $E$ on the central words, with $\Q(\D_r+E)<J$.
On the $J$ selected words of the second type use the same maps,
negating one site, to obtain $-E$. These words form $\mathcal B$.
Their cut $01\mid23$ gives
\[
                     \sum_{w\in\mathcal B}c(w)\le JD
                        =64\cdot8^{-2t}r .
\]

\emph{The diagonal.}
There remain at least $8^{12a-4t}$ central words.
Each central word is the tensor product of two cycles
$01230$ and $01320$ of edge size $8^a$. We recall the
sphere construction, following Behrend \cite{Behrend}, to
keep track of the loss.
Take $v=\lfloor\sqrt{3a+1}\rfloor-1$, $L=2^v$. A label
is a pair $(u,b)$ of vectors in $\{0,\ldots,L-1\}^v$, with
$b$ restricted to a most frequent value of its squared norm.
On the four edges in cyclic order write $u+ib$ for
$i=0,1,2,3$. These vectors fit, since $(4L)^v\le8^a$.
Each site tests the incident pair of edge values, which determines
its label uniquely. A consistent cycle implies
$b_1+b_2+b_3=3b_4$ for the slopes at the four vertices in
a suitable cyclic order. Equal squared norms force all slopes
equal, then all base points equal.

There are at least $L^{2v}/(v L^2)$ labels per cycle.
Since $6a\le2v^2+8v+4$ and $v\le2t$, this is at least
$2^{6a-22t-4}$. Using the two cycles together gives at least
$8^{4a-16t}$ labels per central word. Giving distinct words
disjoint labels yields at least $8^{16a-20t}\ge r$ labels.
Keep $r$ of them. All other word outputs may be set to zero.
The total is $\D_r+E-E$. Upon deleting $\mathcal B$ only the
first two terms remain.
\end{proof}

In particular one cannot justify a reduction to the central
words by postprocessing a fixed four-site extraction at a cost
proportional to the sum of the deleted cut ranks. The unrestricted order of
the whole power remains open.

\begin{corollary}\label{cor:central}
Over every field the same $n,r$ and centrality condition as in
Theorem~\ref{th:deletion} are possible with $2^{10}J$ deleted
words. Their total cut rank is $2^{16}8^{-2t}r$. Both fixed
images have subrank in
$[\lfloor(r/2)^{1/3}\rfloor,64\lceil r^{1/3}\rceil)$.
\end{corollary}
\begin{proof}
Use $2^{10}J$ copies on each side of the cancellation, with the
same $R,h,p,D$ as before. The two supplies still suffice, since
$8^{12a-3t}-2^{10}J\ge8^{12a-4t}$. We have
$r/p^3=8^{4a-20t-2}\ge16^3$ and $2^{10}Jp=2^{16}r$.
The active words have exactly the form \eqref{eq:net}.
Apply Corollary~\ref{cor:sharpnet}, which directly gives the
stated lower and upper bounds on both $\Q(\D_r+E)$ and $\Q(-E)$
over every field. The deleted type has minimum cut at
$01\mid23$, with $D$ terms, so
$\pr(E)\le2^{10}JD=2^{16}8^{-2t}r\le r/2$.
The unused words still give the original diagonal.
\end{proof}

\section{Starting within a factor of three of the optimum}
\label{sec:density}

There is a second way to use the same error. It starts from
an optimal restriction at the preceding power and requires
only elementary bounds on the optimum itself. It gives no
centrality assertion for the retained words.

Write $N_n$ for the actual subrank of the $n$th power in the
fixed field. The retained image below always uses the four
maps that produced the full diagonal.

\begin{theorem}\label{th:density}
Fix any field. For each $n\ge3073$ there are maps on the
$n$th power giving a diagonal of length $r=23N_{n-1}$ and a
set $\mathcal B$ of words with
\[
        \sum_{w\in\mathcal B}c(w)\le 8^{-\lfloor n/7\rfloor}r .
\]
Write $U$ for the sum of the retained outputs and $V$ for the
sum of the deleted outputs. Then $U+V=\D_r$ and
\[
     \lfloor(r/2)^{1/3}\rfloor\le\min\{\Q(U),\Q(V)\}
   \le\max\{\Q(U),\Q(V)\}<64\lceil r^{1/3}\rceil\le 8^{-n}r .
\]
The same four further maps yield $\D_m$ on $U$ and $-\D_m$
on $V$, with $m=\lfloor(r/2)^{1/3}\rfloor$.
New maps on the retained words alone give $\D_r$.
The lengths admitting these estimates with $r\ge N_n/3$
have lower natural density at least $1/15$.
\end{theorem}

\begin{proof}
First,
\begin{equation}\label{eq:coarse}
       24N_i\le N_{i+1},\qquad 24^i\le N_i\le K_i\le64^i.
\end{equation}
For the first inequality condition on the first letter and fix
its shared index. The conditional restrictions use disjoint
output labels. Also $N_0=1$. To see $N_i\le K_i$, expand each
word across its cheapest cut and use the partition rank of a
diagonal. The latter follows, for instance, from the codimension
argument of Section~\ref{sec:cubic}. For a word with $k$ crossing
letters at $01\mid23$, its minimum load $m$ satisfies
$m\le k$ and $2m\le i$, by averaging singleton loads.
Thus $8^m\le 2^{i+k}$. Each position gives sixteen noncrossing
and eight crossing choices. Summing gives
$K_i\le2^i(16+2\cdot8)^i$.

Reserve one letter on $01$ at the first position. Each of the
other $23$ first letters leaves an independent copy of the
preceding power after fixing the new index. Use an optimal
restriction on each. This gives $r$ labels. We will add the
two opposite errors on disjoint word sets under the reserved
first letter.

Set $t=\lfloor(n-1)/12\rfloor\ge256$. Among suffixes of length
$n-1$ use counts
\[
              (4t,t,t,t,t,n-1-8t).
\]
The last count is at least $4t$. The number of such suffixes is
at least
\[
 \binom{12t}{4t}8^{8t}2^{4t}
 \binom{8t}{4t}\binom{4t}{2t}\binom{2t}t^2
           \ \ge\ \frac{2^{55t}}{(12t+1)^5}.
\]
For the first inequality append fixed letters on $23$ to
suffixes of length $12t$. For the second use
$\binom{12t}{4t}\ge 2^{11t}/(12t+1)$. Indeed the maximum
of $\binom{12t}j2^{12t-j}$ occurs at $j=4t$ by successive
ratios. The sum is $3^{12t}\ge2^{19t}$. Use the middle
binomial bound for the other four factors.

Keep active sizes $R=8^{4t}$ and $q=8^{2t}$, with each
crossing edge of size $8^t$. Then $p=8^{6t}$ and $D=8^{4t}$.
Choose
\[
                 J=\lfloor 2^{16}r/p\rfloor+1.
\]
We have $r\ge23\cdot24^{12t}\ge23\cdot2^{55t}$, while
$p^3=2^{54t}$, so $r\ge(16p)^3$. In particular
$2^{16}r\le Jp\le (2^{16}+1)r$.
There are enough suffixes for two disjoint sets of $J$ each.
Indeed $r\le23\cdot64^{n-1}$ and $n-1<12(t+1)$ give
$2J\le 2^{54t+100}$. The inequality
$(12t+1)^5 2^{100}\le 2^t$ holds at $256$ and persists
by successive ratios.

Assign the two groups of words as in Theorem~\ref{th:deletion},
fixing the reserved prefix digit. Apply Corollary~\ref{cor:sharpnet}
and delete the group supporting $-E$. Each of its words has cut
rank at most $D$ at $01\mid23$. Thus
\[
 \pr(E)\le\sum_{w\in\mathcal B}c(w)\le JD
 \le (2^{16}+1)8^{-2t}r\le8^{-\lfloor n/7\rfloor}r,
\]
since $n\le12(t+1)$ and $t\ge256$. Corollary~\ref{cor:sharpnet}
supplies the explicit lower and upper bounds on $\Q(U)$ and
$\Q(V)$ as well as the common compression $C$ of size $m$.
The inequality $64\lceil r^{1/3}\rceil\le8^{-n}r$
follows from $r\ge23\cdot24^{n-1}$ and $24^{12}\ge2^{55}$.
Ignoring the reserved first letter recovers $\D_r$.

Over an infinite field one can also use the shorter argument
of Theorem~\ref{th:structured}. With $J_0=\lfloor64r/p\rfloor+1$
take $J_0$ blocks on each side. Here $64D\le p$,
$J_0\ge64p$ and $64r\le J_0p\le65r$, so \eqref{eq:price}
holds at $s=J_0$. This gives the same deletion budget and the
weaker bound $\Q(U)<J_0\le8^{-\lfloor n/3\rfloor}r$.
This is the version in the initial formal development.

Finally let $g(L)$ count $1\le n\le L$ with
$N_n\le69N_{n-1}$. Then
\[
                24^{g(L)}69^{L-g(L)}\le N_L\le64^L .
\]
Since $24\cdot69^{14}>64^{15}$, this forces $g(L)>L/15$
for every $L>0$. Discarding the first $3072$ lengths leaves
the stated density. On the remaining counted lengths
$N_n\le3r$.
\end{proof}

The construction uses genuine cancellation across words. Both
opposite errors can be omitted if the maps are chosen again.
In particular, the conclusion is about a proposed operation
on an existing restriction. It gives no upper bound on the
best restriction available after deleting those words from the
source.

\section*{Proof verification}
\begingroup\raggedright
The bundled ancillary file \cod{anc/P40Minimax.lean} is a
self-contained Lean~4 formalization (using Lean and
Mathlib~4.37.1, see \cod{anc/lean-toolchain}) covering the
infinite-field four-site tensor estimates below. The
fixed-word applications in Sections~\ref{sec:words}--\ref{sec:density}
are formalized in a separate companion modular \cod{Four.*}
Lean~4 package (469 modules, not bundled in this source
archive). In the existence proofs over infinite fields, the
formalization constructs generic entries using a filter of
polynomial nonvanishing sets and counts generators needed to
recover them. All conclusions about restrictions are over the
original field.
\begin{itemize}
\item In \cod{Four.Generic} (\cod{anc/P40Minimax.lean}), the
predicate \cod{partition} allows all seven cuts. Theorems
\cod{recover}, \cod{cubic} and \cod{split\_loss} yield
\cod{minimax}, which proves \eqref{eq:seven}. Theorems
\cod{half\_upper} and \cod{exact\_seven} give the obstruction of
Proposition~\ref{prop:half} and its rational example.
\item In \cod{Four.Generic} (\cod{anc/P40Minimax.lean}),
\cod{box\_linear}, \cod{box\_cube} and \cod{box\_lift} work
over every field in order four. Together with \cod{universal}
they yield \cod{uniform\_value}, proving \eqref{eq:thirteen}
over infinite fields. The earlier \cod{perturb} covers a
common permutation within every block of
Theorem~\ref{th:structured}.
\item In \cod{Four.Generic.Fiber} (\cod{anc/P40Minimax.lean}),
\cod{vector\_charge}, \cod{step} and \cod{expansion} give
\eqref{eq:step} and the parameter estimate in
Lemma~\ref{lem:expand}. Theorems \cod{incidence} and
\cod{line\_cost} charge the dual tensor and then eliminate
it using a coordinate correction. The proof of
\cod{universal\_network} uses this count directly.
Theorems \cod{actual\_grid} and \cod{twin\_grid} specialize it
to Corollary~\ref{cor:sharpnet} over infinite fields.
\item In the separate companion modular development,
\cod{Four.Path.seven\_labels} and \cod{Four.Path.two} give
Proposition~\ref{prop:two} over $\mathbb Q$ and over infinite
fields, respectively, while \cod{Four.Excision.sharp\_central},
\cod{Four.Prefix.sharp\_prefix} and \cod{sharp\_density}
prove the infinite-field versions of Corollary~\ref{cor:central}
and Theorem~\ref{th:density}, including simultaneous upper
and lower bounds for both images.
\end{itemize}
The finite-field counting arguments, the common-complement
proof of the one-product lower bound, the higher-order results
and Corollary~\ref{cor:activation} are ordinary proofs.
The formal parameter counts do not assert a separate
algebraic-geometric dimension theorem for all fibers.
The bundled integer verification script
\cod{anc/perturbation\_check.py} (with saved output
\cod{anc/perturbation\_check.txt}) checks the $7g$ threshold
inequalities across $131{,}920$ parameter pairs, reproduces
the table from \eqref{eq:integer}, and verifies the combined
column-deficit inequality of Theorem~\ref{th:structured} on
small rectangle families. It does not supply generic entries
for the existence results.
\par\endgroup


\begin{thebibliography}{9}
\raggedright
\bibitem{Behrend}
F.~A. Behrend, \emph{On sets of integers which contain no three
terms in arithmetical progression}, Proc.\ Natl.\ Acad.\ Sci.\
USA \textbf{32} (1946), 331--332.
\bibitem{CY}
Q.~Chen and K.~Ye, \emph{Isotropy and completeness indices of
multilinear maps}, preprint (2025),
\href{https://arxiv.org/abs/2510.27387}{arXiv:2510.27387}.
\bibitem{Removal}
K.~Cui, \emph{A removal theorem for matrix products over arbitrary
fields}, preprint (2026),
\href{https://hexagonmath.org/abs/2612.11467}{Hexagon 2612.11467v1}.
\bibitem{Direct}
K.~Cui, \emph{Prescribing subrank growth under direct sums},
preprint (2026),
\href{https://hexagonmath.org/2612.10002v1}{Hexagon 2612.10002v1}.
\bibitem{Tree}
K.~Cui, \emph{Trees in arithmetic tensor geometry}, version~1.0
(2026),
\href{https://github.com/nfz/math/tree/main/papers/atg-trees}{github.com/nfz/math/tree/main/papers/atg-trees}.
\bibitem{DMZ}
H.~Derksen, V.~Makam and J.~Zuiddam, \emph{Subrank and optimal
reduction of scalar multiplications to generic tensors},
J.\ Lond.\ Math.\ Soc.\ (2) \textbf{110} (2024), e12963,
\href{https://doi.org/10.1112/jlms.12963}{doi:10.1112/jlms.12963}.
\bibitem{Flanders}
H.~Flanders, \emph{On spaces of linear transformations with
bounded rank}, J.\ Lond.\ Math.\ Soc.\ \textbf{37} (1962), 10--16,
\href{https://doi.org/10.1112/jlms/s1-37.1.10}{doi:10.1112/jlms/s1-37.1.10}.
\end{thebibliography}
\end{document}